\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Standing data}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[The degree pair $(88,132)$ in the plane Jacobian problem]{The degree pair $(88,132)$ in the plane Jacobian problem:\\ exclusion of the shape with starting corner $(11,33)$ and final corner $(19/4,8)$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{20 November 2026; revised 23 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, exactly one shape
has maximal degree $132$, up to the exchange of the two polynomials: the standard $(2,3)$-pairs of degrees $(88,132)$ with starting
corner $(11,33)$ and final corner $(19/4,8)$. We show that no such pair exists, when it is
normalised as in Corollary 5.21 of Guccione--Guccione--Valqui. The two sides of the Newton
polygon are described by the results of Guccione--Guccione--Valqui. In suitable polynomial
coordinates the pair is confined to an explicit finite system of polynomial equations. Its
leading part has exactly two solutions, defined over $\mathbb Q(\sqrt{-3})$ and exchanged by
its non-trivial automorphism; for each of
them the system is solved order by order by linear algebra over that field, and the
compatibility conditions of the first twelve orders, six polynomials in three unknowns,
generate the unit ideal. The computation is exact and is reproduced by an ancillary script
(SymPy, and Singular for three Gr\"obner bases). All statements are proved relative to the
cited results. Nothing in this note has been checked by a third party.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L=K[x,y]$,
$[P,Q]=P_xQ_y-P_yQ_x$ and $(m,n)=(2,3)$. We use the notation of \cite{GGV1}: for a weight
$(\rho,\sigma)$, $v_{\rho,\sigma}$ is the weighted degree, $\ell_{\rho,\sigma}$ the leading form,
$\st_{\rho,\sigma}$ and $\en_{\rho,\sigma}$ its end points; $L^{(l)}=K[x^{\pm1/l},y]$.
\emph{Standard $(m,n)$-pairs}, their \emph{starting triple} and their \emph{regular corners}
are defined in \cite[Definitions 4.3, 6.2, 5.5]{GGV1}. Put $t:=xy^4$.

\begin{hypothesis}\label{data}
$(P,Q)$ is a standard $(2,3)$-pair in $L$ with $[P,Q]=J\in K^\times$, $\deg P=88$,
$\deg Q=132$, starting triple $\bigl((11,33),(3,1),(4,-1)\bigr)$, and
$(-1,1)<\operatorname{Succ}_P(1,0)<(-1,0)$ as in \cite[Corollary 5.21(4)]{GGV1}. Thus:
\begin{enumerate}[label=(D\arabic*),leftmargin=3em]
\item the support of $P$ lies in $\{(i,j):4i-j\le 22\}$, that of $Q$ in $\{4i-j\le 33\}$, and
\[
\ell_{4,-1}(P)=\lambda_P\bigl(x^3y\,h(t)\bigr)^2,\qquad \ell_{4,-1}(Q)=\lambda_Q\bigl(x^3y\,h(t)\bigr)^3,
\qquad \lambda_P,\lambda_Q\in K^\times,
\]
with $h\in K[t]$ monic of degree $8$, $h(0)\ne0$
\cite[Proposition 6.1, Theorem 7.6(2)]{GGV1}.
\end{enumerate}
\end{hypothesis}
\begin{theorem}\label{main}
There is no pair $(P,Q)$ as in Standing data~\ref{data}.
\end{theorem}
This is the shape with corners $(11,33)$, $(19/4,8)$ and $(m,n)=(2,3)$ of
\cite[Section 6]{GGV4}: by \cite[Theorem 2.20, items (5), (8), (13)]{GGV4} the second corner
lies on the line through $(11,33)$ of direction $(1/4,1)$ given by the direction of the
starting triple, which is therefore $(4,-1)$, and Lemma~\ref{roots} below shows that the
middle entry of the triple is then necessarily $(3,1)$. We found no exclusion of this shape
in the literature we searched; its novelty is not otherwise verified. The preprint \cite{GGHV17} of the four authors discards all cases
with $\max\{\deg P,\deg Q\}\le150$ except $(75,125)$, using a formula for the intersection
number of a Jacobian pair; in the later version of that work \cite{GGHV19} only an inequality
is obtained, and the authors state that the infinite families cannot be discarded in this
way. They treat in \cite{GGHV22} the shapes of degree below $125$ and obtain the bound $108$.

\section{The roots of $h$}
\begin{lemma}\label{roots}
Let $(P,Q)$ be a standard $(2,3)$-pair in $L$ with a regular corner $((11,33),(4,-1))$. Then
$\frac12\st_{4,-1}(P)=(3,1)$. In Standing data~\ref{data}, $h=(t-c)^8$ with $c\in K^\times$.
\end{lemma}
\begin{proof}
The point $A':=\frac12\st_{4,-1}(P)$ lies in $\mathbb Z\times\mathbb N_0$, on the line through
$(11,33)$ of direction $(1/4,1)$ and below $(11,33)$
\cite[Proposition 5.14 and its proof]{GGV1}: $A'=(11-e,33-4e)$ with $1\le e\le8$. The corner is
of Case II in the sense of \cite[Section 5, before Remark 5.9]{GGV1}: Case I would require
$l-a/b=1-\frac13>1$ \cite[Proposition 5.13]{GGV1}, and Case III would require that $\rho=4$
divides $l=1$ \cite[Proposition 5.17]{GGV1}. If $e\le7$ then $v_{1,-1}(A')<0$, and $A'$ is the
first entry of a regular corner of $(P,Q)$ \cite[Remark 5.11]{GGV1}, which requires
$\gcd(11-e,33-4e)>1$ \cite[Proposition 5.19]{GGV1} (the other alternative of that
proposition, $l-a/b>1$, is impossible for $l=1$); but $\gcd(11-e,33-4e)=\gcd(11-e,11)=1$.
Hence $e=8$ and $A'=(3,1)$.

In $\tilde z:=x^{1/4}y$ one has $\ell_{4,-1}(P)=x^{11/2}p(\tilde z)$ with
$p(\tilde z)=\lambda_P\tilde z^2h(\tilde z^4)^2$; the bracket of $\ell_{4,-1}(P)$ and
$\ell_{4,-1}(Q)$ vanishes, both being powers of $x^3y\,h(t)$ up to constants, $p$ has at least
five distinct roots and $v_{1,-1}(\st_{4,-1}(P))=v_{1,-1}(6,2)>0$. By
\cite[Proposition 5.16]{GGV1} some root $\lambda\ne0$ of $p$ has multiplicity at least
$\frac ml\cdot\frac{a\rho+bl\sigma}{\rho+\sigma}=2\cdot\frac{44-33}{3}=\frac{22}3$ (the root can be
taken different from $0$, the multiplicity $2$ of the root $0$ being smaller than this
bound). A root of $h$ of multiplicity $k$ gives roots of $p$ of multiplicity $2k$; so some
root $c$ of $h$ has multiplicity $k\ge4$, and by \cite[Proposition 5.18]{GGV1} some
$(2,3)$-pair in $L^{(4)}$ has a regular corner at $(\frac{11}4,0)+k(\frac14,1)=(\frac{11+k}4,k)$.
By \cite[Proposition 5.19]{GGV1} this point would be the first entry of a regular corner of
Case I or of Case II. Case II requires $\gcd(11+k,k)>1$ \cite[Proposition 5.14(4)]{GGV1},
which fails for $4\le k\le8$. In Case I, with direction $(\rho,\sigma)$,
\cite[Proposition 1.13, Corollary 5.7(2)]{GGV1} give
$2(\frac{11+k}4\rho+k\sigma)=\frac25(\rho+\sigma)$, which determines $(\rho,\sigma)$, and
\cite[Proposition 5.13]{GGV1} requires a positive integer $a'$ with
$\frac\rho4\cdot2a'=v(P)$ or a positive integer $k'$ with $\frac\rho4k'\in\{v(P),v(Q)\}$,
where $v(P)=\frac25(\rho+\sigma)$ and $v(Q)=\frac35(\rho+\sigma)$. For $k=4,5,6,7$ the
directions are $(76,-71)$, $(24,-19)$, $(116,-81)$, $(68,-43)$ and no such integer exists
(ancillary script). Hence $k=8$.
\end{proof}

\section{The left side}
\begin{lemma}\label{left}
There is $\gamma\in K$ such that
\[
\hat P(z,v):=P\bigl(zv^3+\gamma v^2,\,v^{-1}\bigr),\qquad \hat Q(z,v):=Q\bigl(zv^3+\gamma v^2,\,v^{-1}\bigr)
\]
are polynomials in $z,v$. Then $\hat P$ has total degree $22$ with top form
$\lambda_P z^6(z-cv)^{16}$, $\hat Q$ has total degree $33$ with top form
$\lambda_Q z^9(z-cv)^{24}$, and
\[
\hat P_z\hat Q_v-\hat P_v\hat Q_z=-J\,v .
\]
\end{lemma}
\begin{proof}
The argument is the one of \cite[Section 4, Case $(7,21)$]{GGHV22}; we give it in detail.
Apply the flip $\psi_1$ of \cite[Section 8]{GGV1}, so that the weight $(4,-1)$ becomes
$(\rho_0,\sigma_0)=(-1,4)$, with $\st_{\rho_0,\sigma_0}=(66,22)$ and $\en_{\rho_0,\sigma_0}=(2,6)$
for the flipped $P$, and $\frac1m\st=\frac1n\st=(33,11)$. Let $F$ be the element of
\cite[Theorem 2.6]{GGV1} for $(\rho_0,\sigma_0)$; then $v_{-1,4}(F)=3$. If $\st(F)=(1,1)$ then
$\en(F)\ne(1,1)$, since $F$ is not a monomial \cite[Remark 2.5]{GGV1}, so
$\en(F)\sim\en(P)\sim(1,3)$ and $\en(F)=\frac3{11}(1,3)$, which is impossible; hence
$\st(F)\sim(33,11)$, so $\st(F)=(9,3)=\frac3{11}(33,11)$ and $q=11$ in
\cite[Corollary 7.4]{GGV1}. That corollary applies to the flipped pair (its hypotheses hold
with $(a/l,b)=(33,11)$, and $\rho_0+\sigma_0>0$): for every weight between $(1,-3)$ and
$(\rho_0,\sigma_0)$ at which the pair has an edge, the edge form of $P$ is a power $R^{22}$.
In the original variables: for a weight $(-s,1)$ with $s<3$ carrying an edge with starting
point $(22,66)$, the form is $(xy^3-\gamma y^{3-s})^{22}$ up to a constant, so $s\in\mathbb Z$,
and $s\ge2$ by the condition on $\operatorname{Succ}_P(1,0)$; thus $s=2$. Here
$(22,66)=\en_{4,-1}(P)$ is the starting point of the edge at $\operatorname{Succ}_P(1,0)$:
an edge of $P$ with a direction strictly between $(4,-1)$ and $(1,1)$ starting at $(22,66)$
would end at a point with $v_{1,1}>88=\deg P$ \cite[Remark 1.8]{GGV1}, and by the condition on
$\operatorname{Succ}_P(1,0)$ there is no direction of $P$ between $(1,1)$ and $(-1,1)$; then
\cite[Proposition 3.7]{GGV1} applies. The weights $(-s,1)$ with $s<3$ are in the range of
the corollary, because $v_{-s,1}(22,66)=22(3-s)>0$. The translation $x\mapsto x+\gamma y^{-2}$ removes this
edge \cite[Proposition 3.9]{GGV1} (take $\gamma=0$ if there is no such edge). By
\cite[Proposition 3.9]{GGV1} the leading forms of the translated pair at the weights between
$(4,-1)$ and $(-2,1)$ are unchanged, and its $(-2,1)$-form is the monomial $x^{22}y^{66}$; so
an edge with starting point $(22,66)$ and $s<3$ could only occur for $2<s<3$. The same
corollary applies to the translated pair: it lies in $L^{(1)}$, the form
$\ell_{\rho_0,\sigma_0}$ and the degrees $v_{1,1}$, $v_{0,1}$ of the flipped pair are unchanged,
and so is $F$ (the element $G_0$ of \cite[Theorem 2.6]{GGV1} can be kept, and
$\frac3{11}(1,3)$ is excluded in $L^{(1)}$ as well). Hence the form of such an edge would
again be a power $R^{22}$, with $R$ a $(-s,1)$-homogeneous element of $K[x,y^{\pm1}]$ whose
only possible monomials are $xy^3$ and $y^{3-s}$, which forces $s\in\mathbb Z$. So no edge
with $s<3$ and starting point $(22,66)$ remains. Since the weight $(-3,1)$ lies within a
half-turn of $(4,-1)$, the point $(22,66)$ is then still leading for $(-3,1)$
\cite[Remark 2.10, Proposition 3.7]{GGV1}; hence every monomial $x^iy^j$ of the translated
$P$ satisfies $j\le 3i$, that is, $x^iy^j=z^iv^{3i-j}$ is a monomial in $z=xy^3$, $v=y^{-1}$.
For every weight $(-s,1)$ with $s<3$ the values of $P$ and $Q$ are positive, since $(22,66)$
and $(33,99)$ remain in the supports and $v_{-s,1}(22,66)=22(3-s)$,
$v_{-s,1}(33,99)=33(3-s)$. At the weight $(-2,1)$, if $P$ has an edge there,
\cite[Proposition 7.3]{GGV1} with $T_0=Q$ gives $[\ell(Q),\ell(P)]=0$ and proportional values,
so $\ell(Q)\sim R^{33}$ (the element $R=y(xy^2-\gamma)$, $\gamma\ne0$, is not a proper power)
and the same translation applies. For the translated pair and
$2\le s<3$, the leading forms commute by \cite[Proposition 1.13]{GGV1} (the sum of the values
exceeds $1-s$), so $\ell_{-s,1}(Q)$ is proportional to a power of the monomial
$\ell_{-s,1}(P)=x^{22}y^{66}$ \cite[Proposition 2.1(2)]{GGV1}, hence a monomial at a point
$(i,3i)$; by (D1) such a point of the support has $i\le33$, and $(33,99)$ is in the support,
so $\ell_{-s,1}(Q)$ is the monomial at $(33,99)$ and $j-si\le33(3-s)$ on the support of the
translated $Q$. Letting $s$ tend to $3$ gives $j\le3i$ there.

The translation replaces $x^iy^j$ by monomials $x^{i-r}y^{j-2r}$ of $(4,-1)$-weight
$4i-j-2r$, so (D1) holds for the translated pair with the same leading forms. Since
$x^iy^j=z^iv^{3i-j}$ has $4i-j=i+(3i-j)$, the bound $4i-j\le22$ is the bound on the total
degree, and for $x=zv^3$, $y=v^{-1}$ one has $t=zv^{-1}$ and, by Lemma~\ref{roots},
$(x^3y)^2(t-c)^{16}=z^6(z-cv)^{16}$, which gives the top form; likewise for $Q$. The Jacobian
follows from $dx\wedge dy=-v\,dz\wedge dv$.
\end{proof}

\section{The right side}
Write $X:=x^{1/4}$, so that $L^{(4)}=K[X^{\pm1},y]$.
\begin{lemma}\label{corner}
There are $\lambda\in K^\times$ with $\lambda^4=c$ and $\lambda_2\in K$ such that, with
\[
Y:=\eta+\lambda X^{-1}+\lambda_2X^{-2},\qquad
P_1(X,\eta):=P\bigl(X^4,Y\bigr),\qquad Q_1(X,\eta):=Q\bigl(X^4,Y\bigr),
\]
and with the weight $W(X^i\eta^j):=3i-7j$, every monomial of $P_1$ has $W\le2$ and every
monomial of $Q_1$ has $W\le3$. The monomials of $P_1$ with $W=2$ lie between $X^3\eta$ and
$X^{38}\eta^{16}$, both with non-zero coefficient; those of $Q_1$ with $W=3$ lie between $X$
and $X^{57}\eta^{24}$, both with non-zero coefficient.
\end{lemma}
\begin{proof}
By Lemma~\ref{roots} and its proof, every root $\lambda$ of $\tilde z^4=c$ has multiplicity
$16\ge\frac{22}3$ in $p$, and by \cite[Proposition 5.18]{GGV1} the automorphism
$\varphi(y)=y+\lambda x^{-1/4}$ gives a $(2,3)$-pair $(\varphi P,\varphi Q)$ in $L^{(4)}$ with a
regular corner at $A_1:=(\frac{11}4,0)+8(\frac14,1)=(19/4,8)$, of direction
$(\rho',\sigma')<(4,-1)$. We follow this corner as in the proof of
\cite[Proposition 5.19]{GGV1}. Case II is impossible, because
\cite[Proposition 5.14(4)]{GGV1} requires $\gcd(19,8)>1$; this holds at every step below,
since it depends only on the point $A_1$. In Case III, \cite[Proposition 5.17]{GGV1} gives
$\rho'\mid4$, and the translation $y\mapsto y+\lambda'x^{\sigma'/\rho'}$ produces a $(2,3)$-pair
in $L^{(4)}$ with a regular corner at the same point $A_1$ and a smaller direction. After
finitely many steps Case I occurs, for a pair $(P_1,Q_1)$ and a direction $(\rho,\sigma)$.
There $v_{\rho,\sigma}(P_1)+v_{\rho,\sigma}(Q_1)=\rho+\sigma$ \cite[Proposition 1.13]{GGV1},
while $\en(P_1)=2A_1=\frac23\en(Q_1)$ \cite[Corollary 5.7(2)]{GGV1}. Hence
$2(\tfrac{19}{4}\rho+8\sigma)=\tfrac25(\rho+\sigma)$, that is $(\rho,\sigma)=(12,-7)$,
$v(P_1)=2$, $v(Q_1)=3$. By \cite[Proposition 5.13]{GGV1} either
$\frac12\st(P_1)=(a'/4,0)$ with $a'\in\mathbb N$, which would give $6a'=2$; or
$\{\st(P_1),\st(Q_1)\}=\{(k'/4,0),(1-k'/4,1)\}$ with $k'\in\mathbb N$. If
$\st(P_1)=(k'/4,0)$ then $3k'=2$; so $\st(Q_1)=(k'/4,0)$ with $3k'=3$, that is
$\st(Q_1)=(1/4,0)$ and $\st(P_1)=(3/4,1)$. The directions of the Case III steps decrease strictly from $(4,-1)$ and stay larger than
the direction $(12,-7)$ of the final Case I corner, which is determined by the point $A_1$;
they have $\rho'\in\{1,2,4\}$. The only such direction is $(2,-1)$ (the direction $(4,-3)$ is
smaller than $(12,-7)$), so
there is at most one such step, a translation $y\mapsto y+\lambda_2x^{-1/2}$. Finally
$v_{12,-7}(x^{i/4}y^j)=3i-7j$, $\en(P_1)=(38/4,16)$ and $\en(Q_1)=(57/4,24)$.
\end{proof}

\section{Common coordinates}
Let $\mathcal A$ be the set of formal sums $\sum c_{ij}X^i\eta^j$ ($i\in\mathbb Z$,
$j\ge0$) such that, for every $r$, only finitely many terms have $W=3i-7j\ge r$. It is a
ring containing $K[X^{\pm1},\eta]$; for $f\ne0$ let $W(f)$ be the largest weight of its terms
and $\ell(f)$ the sum of the terms of that weight. Then $\ell(fg)=\ell(f)\ell(g)$ and
$W(fg)=W(f)+W(g)$, and $1+\varepsilon$ is invertible in $\mathcal A$ when $W(\varepsilon)<0$.
\begin{lemma}\label{coord}
Let $\gamma$, $\lambda,\lambda_2$ be as in Lemmas~\ref{left} and~\ref{corner}, and put
\[
\zeta:=z-c\,v-\kappa,\qquad \kappa:=4\lambda^2\lambda_2 .
\]
Write $\hat P=\sum p_{ab}\zeta^av^b$ and $\hat Q=\sum q_{ab}\zeta^av^b$ in $K[z,v]=K[\zeta,v]$.
Then $p_{ab}\ne0$ implies $3b-a\le2$ and $a+b\le22$; $q_{ab}\ne0$ implies $3b-a\le3$ and
$a+b\le33$. Moreover $p_{1,1}$, $p_{16,6}$, $q_{0,1}$, $q_{24,9}$ are non-zero, the part of
$\hat P$ of degree $22$ is $\lambda_P\zeta^{16}(\zeta+cv)^6$, and
$\hat P_\zeta\hat Q_v-\hat P_v\hat Q_\zeta=-J\,v$.
\end{lemma}
\begin{proof}
The substitution $z=\zeta+cv+\kappa$ does not increase the total degree and turns the top
form of Lemma~\ref{left} into $\lambda_P\zeta^{16}(\zeta+cv)^6$; it preserves the bracket. In
$\mathcal A$ the element $Y$ of Lemma~\ref{corner} is $\lambda X^{-1}(1+\varepsilon)$ with
$W(\varepsilon)<0$; it is invertible. The assignment $v\mapsto Y^{-1}$,
$z\mapsto X^4Y^3-\gamma Y$ defines a ring morphism $K[z,v]\to\mathcal A$ which sends $\hat P$
to $P_1$ and $\hat Q$ to $Q_1$, because
$P(x,y)=\hat P\bigl((x-\gamma y^{-2})y^3,y^{-1}\bigr)$ in $K[x,y^{\pm1}]$. Expanding (ancillary
script), the image of $v$ has $W=3$ and leading term $X/\lambda$, and the image of $\zeta$
has $W=-1$ and leading term $4\lambda^2\eta X^2$: the terms of weights $3$ and $0$ cancel by
the choice of $c=\lambda^4$ and $\kappa$. Hence the image of $\zeta^av^b$ has leading term a
non-zero multiple of $\eta^aX^{2a+b}$, of weight $3b-a$, and these monomials are distinct for
distinct $(a,b)$. Therefore, for a non-zero polynomial, the value of $W$ on the image of
$\sum c_{ab}\zeta^av^b$ is $\max\{3b-a:c_{ab}\ne0\}$, and the leading part is the image of the
corresponding terms. Lemma~\ref{corner} gives the values $2$ and $3$ for the images of
$\hat P$ and $\hat Q$; the monomials $X^3\eta$, $X^{38}\eta^{16}$, $X$, $X^{57}\eta^{24}$
correspond to $\zeta v$, $\zeta^{16}v^6$, $v$, $\zeta^{24}v^9$.
\end{proof}

\section{The finite system}
By Lemmas~\ref{roots}--\ref{coord}, a pair as in the standing data yields a solution of the
following system.
\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item $\hat P=\sum p_{ab}\zeta^av^b$ with $a,b\ge0$, $a+b\le22$, $3b-a\le2$;
$\hat Q=\sum q_{ab}\zeta^av^b$ with $a,b\ge0$, $a+b\le33$, $3b-a\le3$; and
$p_{1,1}\,p_{16,6}\,q_{0,1}\ne0$.
\item $\hat P_\zeta\hat Q_v-\hat P_v\hat Q_\zeta=-J\,v$ with $J\in K^\times$.
\item The part of $\hat P$ on the line $a+b=22$ is $\lambda_P\,\zeta^{16}(\zeta+c\,v)^6$, with
$\lambda_P,c\in K^\times$.
\end{enumerate}
In (S1), $\hat P$ has $89$ possible monomials and $\hat Q$ has $187$. Call the terms with
$3b-a=2-k$ the \emph{layer $k$} of $\hat P$ and those with $3b-a=3-k$ the layer $k$ of
$\hat Q$, and write $\hat P=\sum_{k\ge0}P_k$, $\hat Q=\sum_{k\ge0}Q_k$. The bracket of a term
of layer $i$ of $\hat P$ with a term of layer $j$ of $\hat Q$ is a monomial $\zeta^av^b$ with
$3b-a=3-(i+j)$, and $v$ has $3b-a=3$. So (S2) is equivalent to the \emph{equations of order
$k$}:
\begin{equation}\label{order}
\sum_{i+j=k}\{P_i,Q_j\}=\begin{cases}-J\,v,&k=0,\\ 0,&k\ge1,\end{cases}
\qquad \{f,g\}:=f_\zeta g_v-f_vg_\zeta .
\end{equation}
With $s:=\zeta^3v$, the layers of order $0$ are
\[
P_0=p_{1,1}\,\zeta v\,(1+a_1s+\dots+a_5s^5),\qquad Q_0=q_{0,1}\,v\,(1+h_1s+\dots+h_8s^8),
\]
with $a_5\ne0$ by (S1).
\begin{lemma}\label{normal}
If \textup{(S1)--(S3)} has a solution, it has one with $p_{1,1}=q_{0,1}=a_1=c=1$ and
$p_{0,0}=q_{0,0}=q_{16,6}=0$. For such a solution $J=-1$, $\lambda_P=a_5$, and
$(a_2,\dots,a_5,h_1,\dots,h_8)$ is one of exactly two tuples, which have their entries in
$\mathbb Q(\sqrt{-3})$ and are exchanged by its non-trivial automorphism; in both, $T:=1/a_5$ is a root of
\[
150994944\,T^2-314828451840\,T+1291756832812537=0,
\]
whose discriminant is $-3\cdot476472471552^2$, and
\begin{gather*}
a_2=\tfrac{33207559840-1179648T}{87282533261},\quad
a_3=\tfrac{9142619992576-948436992T}{111808925107341},\quad
a_4=\tfrac{35168631085056-8204058624T}{4222117981434353},\\
h_1=4,\quad h_2=\tfrac{132959026424-1179648T}{37406799969},\quad
h_3=\tfrac{17130979691392-721944576T}{10164447737031},\\
h_4=\tfrac{23190255008542720-2265018531840T}{47742411020834607},\quad
h_5=\tfrac{65536T+154611184}{1175013\,T},\quad
h_6=\tfrac{6291456T+42564276664}{1839678687\,T},\\
h_7=\tfrac{132830239360-4718592T}{69469771371\,T},\quad
h_8=\tfrac{25761882159104-5173673984T}{484505342131811\,T}.
\end{gather*}
\end{lemma}
\begin{proof}
The equation of order $0$ in \eqref{order} reads, for the coefficient of $v$,
$p_{1,1}q_{0,1}=-J$, and for the coefficient of $vs^k$, $1\le k\le12$,
\begin{equation}\label{zero}
\sum_{i}(5i-2k+1)\,a_i\,h_{k-i}=0\qquad(a_0=h_0=1,\ 0\le i\le5,\ 0\le k-i\le8),
\end{equation}
because $\{\zeta^{3i+1}v^{i+1},\zeta^{3j}v^{j+1}\}=(3i-2j+1)\,\zeta^{3(i+j)}v^{i+j+1}$. The system
\eqref{zero} has no solution with $a_1=0$ and $a_5\ne0$ (Gr\"obner basis, ancillary script).
The system (S1)--(S3) is preserved by
$(\hat P,\hat Q)\mapsto(\gamma'\hat P(\alpha\zeta,\beta v),\delta\hat Q(\alpha\zeta,\beta v))$,
which multiplies $p_{1,1}$ by $\gamma'\alpha\beta$, $q_{0,1}$ by $\delta\beta$, each $a_i$ by
$(\alpha^3\beta)^i$ and $c$ by $\beta/\alpha$. Since $a_1\ne0$ we may assume
$p_{1,1}=q_{0,1}=a_1=c=1$; then $J=-1$, and comparing the coefficients of $\zeta^{16}v^6$ in
$P_0$ and in (S3) gives $\lambda_P=a_5$. Adding constants to $\hat P$ and $\hat Q$, and
replacing $\hat Q$ by $\hat Q-(q_{16,6}/a_5)\hat P$, preserves (S1)--(S3) and the layers of
order $0$, since $\hat P$ has no term in layer $0$ of $\hat Q$. Finally, with $a_1=1$ and
$a_5\ne0$ the system \eqref{zero} has exactly two solutions, in which $T=1/a_5$ satisfies
the quadratic equation stated (Gr\"obner basis, ancillary script), and the displayed
expressions satisfy \eqref{zero} for each root $T$ (ancillary script).
\end{proof}
\begin{proposition}\label{nosol}
The system \textup{(S1)--(S3)}, normalised as in Lemma~\ref{normal}, has no solution.
\end{proposition}
\begin{proof}[Proof (exact computation)]
Fix one of the two tuples of Lemma~\ref{normal}; its entries lie in
$E:=\mathbb Q(\sqrt{-3})$, and (S3) fixes the coefficients of $\hat P$ on the line $a+b=22$:
$p_{16+j,6-j}=a_5\binom6j$. For $k\ge1$ the equation of order $k$ in \eqref{order} is
$\{P_k,Q_0\}+\{P_0,Q_k\}=-\sum_{0<i<k}\{P_i,Q_{k-i}\}$: a linear system $A_kx_k=b_k$ in the
vector $x_k$ of the coefficients of layer $k$ not fixed by (S3) or by the normalisation,
with a matrix $A_k$ with entries in $E$ and a right-hand side depending on the earlier
layers. Reducing $A_k$ to echelon form expresses the pivot coordinates of $x_k$ through $b_k$
and the coordinates which remain free, and the rows of the echelon form without pivot give
\emph{conditions}: polynomials over $E$ in the free coordinates of the layers $\le k$, which
vanish on every solution. Carrying this out for $k=1,\dots,12$ (ancillary script): exactly
three coordinates remain free, namely $q_{23,8}$ (layer $2$), $q_{24,8}$ (layer $3$) and
$q_{22,7}$ (layer $4$), and there are six conditions, one for each of $k=8,9,10,11$ and two
for $k=12$. These six polynomials generate the unit ideal of $E[q_{23,8},q_{24,8},q_{22,7}]$
(Gr\"obner basis, Singular \cite{Singular}; the script writes the input file). Hence there is
no solution with this tuple. The other tuple is obtained by the non-trivial automorphism
of $E$, which transforms the whole computation, so the conclusion is the same.
\end{proof}
As a check of the procedure, the script repeats the computation without condition (S3): it
then finds four free coordinates and four conditions for $k\le12$, all vanishing when the
free coordinates are $0$, in agreement with the fact that $(P_0,Q_0)$ alone satisfies (S1)
and (S2).

\begin{proof}[Proof of Theorem~\ref{main}]
A pair as in the standing data gives a solution of (S1)--(S3) by
Lemmas~\ref{roots}--\ref{coord}, hence a normalised one by Lemma~\ref{normal}, contradicting
Proposition~\ref{nosol}.
\end{proof}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} the reduction of
Theorem~\ref{main} to Proposition~\ref{nosol} (Lemmas~\ref{roots}--\ref{normal}). The inputs
are (D1), which rests on \cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}, and
\cite[Definition 6.2, Theorem 2.6, Remarks 2.5, 2.10, 5.11, Corollaries 5.7, 7.4,
Propositions 1.13, 2.1, 3.7, 3.9, 5.13, 5.14, 5.16, 5.17, 5.18, 5.19, 7.3]{GGV1}, as indicated.
The condition on $\operatorname{Succ}_P(1,0)$ in the standing data is the one of
\cite[Corollary 5.21(4)]{GGV1}, which is established there for the standard pairs attached
to a minimal counterexample; the theorem is stated under this condition.
\item \textbf{Verified by exact computation:} Proposition~\ref{nosol}; the statements on
the system \eqref{zero} in Lemma~\ref{normal}; the arithmetic of Lemmas~\ref{roots}
and~\ref{corner}; the leading terms in Lemma~\ref{coord} (ancillary file
\texttt{verify\_88\_132.py} in the folder \texttt{anc}; SymPy for the linear algebra over
$\mathbb Q(\sqrt{-3})$, and Singular for three Gr\"obner bases, for which the script writes
the input files). The result depends on the correctness of these computations.
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself; a new bound
on the degree of a counterexample (see \cite{GGHV22} for the one obtained by the four
authors). The same shape with $P$ and $Q$ exchanged is covered by exchanging them, provided
the condition on $\operatorname{Succ}$ holds for the polynomial of degree $88$; both
conditions are part of \cite[Corollary 5.21(4)]{GGV1}. The
completeness of the list of \cite{GGV4} is not re-examined.
\item \cite[Proposition 7.3 and Corollary 7.4]{GGV1}, on which Lemma~\ref{left} rests, are
stated in \cite{GGV1} with the indication that their proofs mimic those of Proposition 7.1
and Corollary 7.2; they are applied here to a Laurent translate, as in
\cite[Section 8]{GGV1} and \cite{GGHV22}. The references \cite{GGV4} and \cite{GGHV22} are
arXiv preprints.
\item The argument has been prepared by the author with AI assistance (Claude, Anthropic).
Nothing in this note has been checked by a third party; it has not been validated by
professionals.
\end{itemize}

\end{document}